\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=29mm,top=28mm,bottom=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quantitative stability for Young's convolution inequality and the Hausdorff-Young inequality on locally compact groups},
pdfauthor={Shiwei Chen},pdfsubject={Harmonic analysis on locally compact groups}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}

\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\G}{\Gamma}
\newcommand{\M}{\mathcal M}

\newcommand{\F}{\mathcal F}
\newcommand{\LL}{\mathcal L}
\newcommand{\BB}{\mathcal B}
\newcommand{\pp}{\boldsymbol p}
\newcommand{\eps}{\varepsilon}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\law}{\mathcal L}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Stability for Young and Hausdorff--Young]{Quantitative stability for Young's convolution inequality and the Hausdorff--Young inequality on locally compact groups}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}. Version 1.0.0.}
\date{December 21, 2026}
\begin{document}
\begin{abstract}
For complex inputs on a second-countable unimodular locally compact
group, we prove quantitative stability at constant one in the multilinear
Young inequality. A deficit $\eps$ forces all factors onto a chain of
cosets of a compact open subgroup, up to $O(\eps)$ of their respective
probability masses. Their phases come from one character of the subgroup.
The optimal power in each $L^{p_i}$ distance is $1/\max(2,p_i)$.
A comparison of probability laws obtained by deleting one coordinate
also treats modular weights, reverse convolution and graph integrals.
For Hausdorff--Young, a Harnack inequality transfers the fourth moment
estimate to every $1<p<2$ in the group von Neumann algebra. We obtain
the sharp local quadratic coefficient $(p-1)/2$. We also classify Fourier
support products below $3/2$ and determine a sharp binary entropy bound
for products of independent variables close to subgroup laws.
\end{abstract}
\maketitle

\section{Two stability theorems}\label{intro}

We study the number one in two norm inequalities. Its special feature
is already visible on a finite group. The uniform probability measure on
a subgroup absorbs any probability on that subgroup under convolution.
Consequently, if two inputs on the subgroup are perturbed, the change
in their convolution has no term of first order. This cancellation will
allow us to recover the same subgroup from all the inputs without
losing a square root in the error.

All groups are second-countable locally compact Hausdorff groups, with
left Haar measure $dx$ and identity $e$, unless specified otherwise.
Write $|A|$ for Haar measure, $U_A$ for its normalization on a set of
positive finite measure, and $\T$ for the unit circle. Products in $G$
are ordered. Equalities of functions are understood almost everywhere.
For $p>0$ define
\[
 M_p f=(\sgn f)|f|^{p/2},\qquad \sgn z=z/|z|\quad(z\ne0).
\]
We set $\sgn 0=1$. Thus $M_p$ takes unit $L^p$ vectors to unit $L^2$
vectors. Constants in $O$ and $\lesssim$ are independent of the group
and of Haar normalization. Subscripts indicate allowed parameters.

\subsection{Young's inequality}
First suppose $G$ is unimodular. Fix
\begin{equation}\label{indices}
 k\ge3,\qquad 1<p_i<\infty,\qquad
 \sum_{i=1}^k 1/p_i=k-1,\qquad \theta_*=\min_i(1-1/p_i).
\end{equation}
On $\Sigma=\{x_1\cdots x_k=e\}$ let $d\sigma$ integrate the first
$k-1$ coordinates independently against Haar measure, solving for the
last. For $\|f_i\|_{p_i}=1$ put
\[
 \Lambda(\boldsymbol f)=\int_\Sigma\prod_i f_i(x_i)\,d\sigma,
 \qquad \eps=1-|\Lambda(\boldsymbol f)|.
\]
A \emph{matching family} is specified by a compact open subgroup $K$,
elements $t_0,\ldots,t_k$ with $t_0=t_k=e$, a continuous character
$\chi:K\to\T$, and scalars $a_i\in\T$. It has the form
\begin{equation}\label{models}
 C_i=t_{i-1}^{-1}Kt_i,\qquad
 F_i(t_{i-1}^{-1}ut_i)=|C_i|^{-1/p_i}a_i\chi(u)\quad(u\in K),
 \qquad F_i|_{C_i^c}=0 .
\end{equation}
Here $|C_i|=|K|$. With $D_i=\|M_{p_i}f_i-M_{p_i}F_i\|_2$ we have
the following result.

\begin{theorem}[Multilinear Young stability]\label{young}
The deficit is nonnegative. There are $c_k,C_k>0$ such that if
$\eps\le c_k\theta_*$, there is a matching family with
\begin{equation}\label{square}
 \int_{C_i^c}|f_i|^{p_i}\le D_i^2\le C_k\eps/\theta_*,
 \qquad
 \|f_i-F_i\|_{p_i}\le C_{\pp}\eps^{1/\max(2,p_i)}
 \quad(1\le i\le k).
\end{equation}
Conversely, for every matching family,
\begin{equation}\label{converse}
 \eps\le C_{\pp}\sum_i D_i^2 .
\end{equation}
The matching families give all cases of equality. Each norm power and
the mass power in \eqref{square} are optimal, even on the group of order two.
\end{theorem}

The norm version follows by taking the last factor to be a reflected
norming functional. In particular the theorem covers groups with
torsion. Characters are only needed on $K$. For example, the nontrivial
characters of the alternating subgroup of $S_3$ cannot extend to $S_3$,
since conjugation by a transposition inverts a three-cycle.

\subsection{Hausdorff--Young}
Use the left regular representation $\lambda$ and set
$Tf=\int f(x)\lambda_x\,dx$ initially on $L^1$. For the group von
Neumann algebra $\M=VN(G)$ write $\tau$ for the Plancherel trace.
The Plancherel map identifies $L^2(G)$ with $L^2(\M,\tau)$.
We write $\|\cdot\|_s$ also for the tracial norm
$\tau(|\cdot|^s)^{1/s}$. The Hausdorff--Young contraction
$T:L^p(G)\to L^q(\M,\tau)$, $1/p+1/q=1$, $1\le p\le2$, follows
by interpolation with the $L^1$ to operator norm bound
\cite{Kunze,CMMP}. This formulation works without a type~I assumption.

Write $\mathcal A_s$ for the family of functions
\begin{equation}\label{HYmodel}
 F_s(ut)=|K|^{-1/s}a\chi(u)\quad(u\in K),\qquad F_s=0\text{ off }Kt ,
\end{equation}
where $K,\chi,a$ are as above and $t\in G$. Put
$d_s(f)=\inf_{F\in\mathcal A_s}\|f-F\|_s$, with empty infimum $+\infty$.

\begin{theorem}[Hausdorff--Young stability]\label{hy}
Suppose $G$ is unimodular, $1<p<2$, $\|f\|_p=1$, $q=p/(p-1)$. Set
\[
 D=1-\|Tf\|_q,\qquad \phi=\pi(1/p-1/2),\qquad
 \beta(p)=\min(\tan\phi,\cot\phi).
\]
For absolute $c,C>0$, if $D\le c\beta(p)$, some model \eqref{HYmodel}
satisfies
\begin{equation}\label{hybound}
 \|M_p f-F_2\|_2^2+\|f-F_p\|_p^2+\int_{(Kt)^c}|f|^p
       +\|Tf-TF_p\|_q^2\le C D/\beta(p).
\end{equation}
The equality cases are exactly $\mathcal A_p$. Conversely,
$D\le C_p d_2(M_p f)^2$. For fixed $p$ and $D\to0$, uniformly in $G$,
\begin{equation}\label{coefficient}
 D\ge \frac{p-1}{2}\,d_p(f)^2-O_p(D^{1/2+1/p}).
\end{equation}
The quadratic coefficient is optimal. So are the orders at both ends
in $\beta(p)\asymp\min(p-1,2-p)$.
\end{theorem}

When no compact open subgroup exists, the small-deficit hypotheses in
both theorems are impossible. On $\R^d$ the best constants are smaller
than one, and equality at those constants belongs to a different
stability problem.

\subsection{Context}
Beckner \cite{Beckner} and Brascamp and Lieb \cite{BL} determined the
sharp Euclidean constants for convolution. Christ \cite{ChristY,ChristF}
studied Euclidean near extremizers and a quadratic refinement of the
sharp Hausdorff--Young inequality. On torsion-free discrete groups
Charalambides and Christ \cite[Theorems 1.1--1.3]{CC} proved
concentration at a point for Young, and studied Hausdorff--Young on
$\Z^d$. Eisner and Tao \cite[Proposition 5.4 and Theorem 1.4]{ET}
obtained qualitative inverse statements on locally compact abelian
groups, including phase information in the $U^2$ setting. See also
Kova\v{c} and Rogers \cite{KRog} for multiple autocorrelations.

For general unimodular groups, Kunze \cite{Kunze} developed the
noncommutative Fourier inequality. Russo \cite{Russo,RussoOp} studied
its norm, equality and integral operator estimates. Fournier
\cite[Theorems 1--4]{Fournier} established uniform gaps in the absence
of compact open subgroups and described equality in both inequalities.
His proof already uses approximate translation invariance and the
fourth moment. Klein and Russo \cite{Klein} related even Fourier
moments to convolution. Nielsen \cite{Nielsen} treated the modular
Young inequality. Wu and Yang \cite[Theorem 1.1]{WY} give sharp forward
and reverse convolution constants on second-countable locally compact
groups. They also study Fourier constants on classes of Lie groups
\cite{WYL}.

Here the aim is a simultaneous estimate for the complex inputs,
including the matching of translations, the common local character,
and the optimal powers. We compare laws on the same product constraint
in Section~\ref{delete}, then recover phases in Section~\ref{forward}.
The modular weights arise as Jacobians and also give a reverse theorem
in Section~\ref{reverse}. Section~\ref{fourier} transfers a deficit
for a specified function through an analytic strip. Sections~\ref{graphs}
and~\ref{support} treat graphs and Fourier support. The final two
applications distinguish dependent and independent products. Only the
latter satisfy the sharp local entropy bound proved here.

\section{Recovering cosets from deleted coordinates}\label{delete}

We allow non-unimodular groups in this section. For probability laws,
write $h(P,Q)=\|\sqrt{dP}-\sqrt{dQ}\|_2$, using any common dominating
measure. Total variation is half the variation norm of the difference.
We use
\begin{equation}\label{metrics}
 \TV(P,Q)\le h(P,Q),\qquad h^2(P,Q)\le2\TV(P,Q),\qquad
 h^2(P,Q)\le\KL(P\mid Q).
\end{equation}
The first two follow by factorization and a pointwise bound. For the
third, Jensen gives $\KL(P\mid Q)\ge-2\log\int\sqrt{dP\,dQ}$.
All three distances decrease under projection. If two laws have the
same marginal on some variables, their squared Hellinger distance is
the mean squared distance between the corresponding conditional laws.
These facts follow from Cauchy--Schwarz and disintegration, available
here on standard Borel spaces. Also
$|\sqrt{P(A)}-\sqrt{Q(A)}|\le h(P,Q)$.

Let $Z=X_1\cdots X_k$ and let $P$ be any law on this constraint.
Choose reference probabilities $\rho_i$ on $G$ with Haar densities
and a probability $\nu$ for $Z$, possibly a point mass. In the
\emph{deletion law} $R_i$, draw $Z$ and the $X_j$ with $j\ne i$
independently from $\nu$ and $\rho_j$, then solve for $X_i$.
We do not require these reference laws to be marginals of $P$.

\begin{lemma}[Coset chain]\label{chain}
Suppose $k\ge3$, $h(P,R_i)\le\sqrt2 d$ for all $i$ and
$0\le d\le1/4096$. There are cosets of compact open subgroups
\[
 C_i=K_{i-1}a_i=a_i K_i
\]
with
\begin{equation}\label{local}
 \TV(\rho_i,U_{C_i})\le40d,\qquad \rho_i(C_i^c)\le400d^2 .
\end{equation}
In particular, the right stabilizer of $C_i$ is the left stabilizer
of $C_{i+1}$. If $\nu=\delta_e$, $P$ is supported on $\Sigma$, and
$470kd^2<1$, the $a_i$ can be chosen with product $e$. Then for
$t_i=a_1\cdots a_i$, $t_0=e$, $K=K_0$ the supports are as in
\eqref{models}. There is a common law $Q$ obtained by any deletion
using the uniform laws on those cosets, and
\begin{equation}\label{root}
 h(\rho_i,U_{C_i})+h(P,Q)\lesssim_k d.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Three adjacent factors.}
The triangle inequality gives $h^2(R_i,R_j)\le8d^2$. Denote the
three factors by $A,B,C$, with reference laws $\alpha,\beta,\gamma$.
If the products to their left and right are $U,V$, the local equation is
$ABC=w=U^{-1}ZV^{-1}$. For each of these three deletions, all the
exterior data have the same product law.

Compare deletion of $C$ with deletion of $A$, conditioning also on
$B=b$. The laws of $C$ are $L_b=\law(b^{-1}A^{-1}w)$ for fresh
$A\sim\alpha$, and $\gamma$. Thus
$\E_{w,b}\TV(L_b,\gamma)^2\le8d^2$. With $b,b'$ independent of law
$\beta$ and the same $w$, $L_{b'}=(b'^{-1}b)L_b$, where group
multiplication of a measure denotes pushforward. Writing
$\ell_\xi(g)=\TV(g\xi,\xi)$ gives
\[
 \E\ell_\gamma(b'^{-1}b)^2\le32d^2 .
\]
Next compare deletion of $C$ with deletion of $B$ given $A$ and
the exterior. With $\lambda=\law(B^{-1})$ for $B\sim\beta$, this gives
$\E_c h^2(\gamma,\lambda c)\le8d^2$, where $c=A^{-1}w$.
Choose $c_0$ with $h(\gamma,\lambda c_0)\le3d$. Right translation
preserves left translation distances. Hence for independent $r,s$
of law $\lambda$, Minkowski's inequality gives
\begin{equation}\label{mean}
 \big(\E\ell_\lambda(rs^{-1})^2\big)^{1/2}
 \le(\sqrt{32}+6)d\le12d.
\end{equation}

\emph{A compact open subgroup.}
Fix $s=z$ with the same second moment bound $144d^2$. Abbreviate
$\ell=\ell_\lambda$, put $\delta=1/64$ and set
\[
 E=\{r:\ell(rz^{-1})\le\delta\},\qquad
 \eta=1-\lambda(E)\le144\cdot64^2d^2\le9/256 .
\]
Inversion preserves Haar null sets, so $\lambda$ has an $L^1$ density.
Continuity of translations in $L^1$ makes $E$ closed and a neighborhood
of $z$. Take compact $D$ with $\lambda(D)>3/4$. If $g\notin DD^{-1}$
then $D$ and $gD$ are disjoint, so $\ell(g)>1/2$. Thus
$E\subset DD^{-1}z$ is compact.

Let $K=EE^{-1}$. The length $\ell$ is subadditive and invariant under
inversion, so $\ell\le2\delta$ on $K$. For $g\in K^2$,
$\lambda(E)+\lambda(gE)\ge2-2\eta-4\delta>1$. Hence $g\in K$,
which makes $K$ a compact open subgroup. Since $E\subset Kz$,
for $r\notin Kz$ the translate $(rz^{-1})Kz$ is disjoint from $Kz$.
The bound at $z$ yields
\[
 \lambda((Kz)^c)\le144d^2/(1-2\eta)^2\le180d^2 .
\]
Averaging the left translates over $K$ makes the restriction to $Kz$
uniform with its original mass. Consequently
$\TV(\lambda,U_{Kz})\le2\delta+\eta$. The law $\xi$ of $rs^{-1}$
is within $2(2\delta+\eta)$ of $U_K$ in total variation. For $g\in K$
the common part of $\xi$ and $g^{-1}\xi$ has mass at least
$1-4(2\delta+\eta)\ge1/2$. Integrate
$\ell(g)^2\le2\ell(u)^2+2\ell(gu)^2$ over that part. By \eqref{mean},
$\ell(g)^2\le8\cdot 144d^2$. A second averaging gives
\begin{equation}\label{avg}
 \TV(\lambda,U_{Kz})\le34d+180d^2\le35d.
\end{equation}

\emph{Matching.}
Take $C_B=z^{-1}K$, $C_C=Kzc_0$. The choice of $c_0$ and
\eqref{avg} give $\TV(\gamma,U_{C_C})\le38d$ and
$\sqrt{\gamma(C_C^c)}\le(3+\sqrt{180})d<20d$ for $d>0$.
The non-strict bounds hold also at zero.
Comparing deletion of $A$ with deletion of $B$ given $C$ gives
$h(\alpha,c'_0\lambda)\le3d$ for some $c'_0$, since
$A=wC^{-1}B^{-1}$. Set $C_A=c'_0 Kz$ and apply the same bounds.
The consecutive stabilizers are $z^{-1}Kz$ and $K$. In these steps
translations and inversion take uniform coset probabilities to uniform
coset probabilities, since Haar measure on a compact subgroup is
bi-invariant.

Distinct such cosets have uniform laws at total variation distance at
least $1/2$. Indeed, translate a common point to $e$ if there is one.
The intersection is a subgroup of index at least two in the larger
subgroup. Hence $80d<1/2$ forces agreement on overlapping triples,
proving \eqref{local} along the chain.

\emph{Closing the chain and improving the metric.}
For each $i$ take $j\ne i$. Since $(R_j)_{X_i}=\rho_i$,
\[
 P(X_i\notin C_i)\le(20+\sqrt2)^2d^2\le470d^2 .
\]
In the fixed-product case the union bound selects $a_i\in C_i$
with product $e$ under the stated hypothesis. Successive conjugation
gives $K_i=t_i^{-1}Kt_i$. On writing $X_i=t_{i-1}^{-1}u_it_i$,
the coset constraint becomes $u_1\cdots u_k=e$ on $K$. The independent
uniform construction of $Q$ now agrees in every deletion chart.

In $R_i$ the free factors all lie in their prescribed cosets except
with probability at most $400(k-1)d^2$. Conditional on success, they
are still independent and, transported to $K$, each law is within
$40d+400d^2\le41d$ of Haar probability in total variation. Freeze
all but two free factors. If either of these two is Haar, the
completion is Haar, by translation and inversion. Expanding the two
laws as Haar plus signed errors of zero mass therefore cancels both
linear terms. The product of the error variation norms is at most
$(2\cdot41d)^2$. Thus
\begin{equation}\label{cancel}
 \TV((R_i)_{X_i},U_{C_i})\le[400(k-1)+2\cdot41^2]d^2 .
\end{equation}
Use \eqref{metrics} and compare with $(R_j)_{X_i}=\rho_i$ to obtain
$h(\rho_i,U_{C_i})\lesssim_k d$. Hellinger affinities multiply for
independent products, so $h^2(R_i,Q)\le\sum_{j\ne i}h^2(\rho_j,U_{C_j})$.
The triangle inequality proves \eqref{root}.
\end{proof}

\begin{lemma}[Geometric means of densities]\label{gibbs}
Let $r_j$ be finitely many probability densities relative to a common
measure, with laws $R_j$. Let $w_j>0$ sum to one, $L=\int\prod r_j^{w_j}$.
Then $L\le1$. If $L>0$ and $P$ has density $L^{-1}\prod r_j^{w_j}$,
\[
 \sum_j w_j\KL(P\mid R_j)=-\log L .
\]
\end{lemma}
\begin{proof}
Apply H\"older and expand the logarithms on the positive-density set
of $P$. Each negative part is integrable since
$u\log(1/u)\le1/e$ on $(0,1]$ when integrated against $R_j$ with
$u=dP/dR_j$. The finite sum identity then controls each positive part.
\end{proof}

\section{Forward convolution and phases}\label{forward}

We prove Theorem~\ref{young} together with its modular extension.
Throughout this section and the next the convention for the modular
function is $|Ea|=\Delta(a)|E|$. Convolution uses left Haar measure,
$(f*g)(x)=\int f(y)g(y^{-1}x)\,dy$.

\begin{theorem}[Weighted forward inequality]\label{modular}
For arbitrary $G$ and \eqref{indices}, Theorem~\ref{young} holds with
$\Lambda$ replaced by
\begin{equation}\label{weighted}
 \Lambda_\Delta(\boldsymbol f)
   =\int_\Sigma\prod_{j=1}^k (f_j\Delta^{b_j})(x_j)\,d\sigma,
 \qquad b_j=\sum_{i<j}(1-1/p_i).
\end{equation}
The amplitudes in \eqref{models} use $|C_i|=|K|\Delta(t_i)$.
For $n=k-1$, $1/r=\sum_{j=1}^n1/p_j-(n-1)$, the output
\begin{equation}\label{out}
 u=(f_1\Delta^{b_1})*\cdots*(f_n\Delta^{b_n})
\end{equation}
has $\|u\|_r\le1$. If $\|u\|_r\ge1-\eps$ with $\eps$ sufficiently
small, \eqref{square} holds for the inputs.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{young} and~\ref{modular}]
\emph{Change of coordinates.}
For $X_1\cdots X_k=e$, Haar measure on the coordinates other than
$i$ has density
\[
 J_i=\Delta(X_1\cdots X_i)^{-1}
\]
relative to $\sigma$. Indeed, put $A=X_1\cdots X_{i-1}$ and
$B=X_{i+1}\cdots X_{k-1}$. Replacing $X_i$ by
$X_k=B^{-1}X_i^{-1}A^{-1}$ contributes
$\Delta(X_i)^{-1}\Delta(A)^{-1}$ by inversion and right translation.
For $i=k$, $J_k=1$. Take $\rho_i=|f_i|^{p_i}$, identifying laws with
their densities, and $\theta_i=1-1/p_i$. Then
\[
 r_i=J_i\prod_{j\ne i}\rho_j(X_j),\qquad
 \prod_i r_i^{\theta_i}=\prod_j |f_j(X_j)|\Delta(X_j)^{b_j}.
\]
Indeed the exponent of $\Delta(X_j)$ from the Jacobians is
$-\sum_{i\ge j}\theta_i=b_j-1$ and $\prod_j\Delta(X_j)=1$.
These $r_i$ are the deletion densities with $\nu=\delta_e$.
Lemma~\ref{gibbs} gives $1-\eps\le L\le1$ and, for small deficit,
$h(P,R_i)\le\sqrt2 d$ with
$d^2=-\log L/(2\theta_*)$. Thus \eqref{root} holds if
$\eps\le c_k\theta_*$ for sufficiently small $c_k$. In particular
$d^2\lesssim\eps/\theta_*$. On a matching family all $R_i$ coincide
with $Q$, and the product phase is constant, so equality holds.

\emph{Transfer of the phase.}
Put $W=\prod_i\sgn f_i(X_i)$ and let $a$ be the phase of the integral.
Since $\E_P W=\Lambda_\Delta/L$,
\[
 \|W-a\|_{L^2(Q)}
 \le\|W-a\|_{L^2(P)}+2h(P,Q)
 \le\sqrt{2\eps}+2h(P,Q).
\]
On $K$ with Haar probability define
$g_i(u)=\sgn f_i(t_{i-1}^{-1}ut_i)$. Taking real parts after removal
of $a$ gives
\begin{equation}\label{phase}
 \left|\E_{u_1\cdots u_k=e}\prod_i g_i(u_i)\right|\ge1-\eta,
 \qquad \eta\lesssim_k\eps/\theta_* .
\end{equation}

Use the transform $\widehat g(\pi)=\int_K g(u)\pi(u)\,du$, preserving
the order of factors. For irreducible unitary $\pi$ of dimension
$d_\pi$ put $v_i(\pi)=\sqrt{d_\pi}\|\widehat g_i(\pi)\|_{\HS}$.
Peter--Weyl and Plancherel give $\|v_i\|_2=1$ and
\begin{equation}\label{pw}
 1-\eta\le\left|\sum_\pi d_\pi\tr\Big(\prod_i\widehat g_i(\pi)\Big)\right|
 \le\sum_\pi d_\pi^{1-k/2}\prod_i v_i(\pi).
\end{equation}
For the bound use two Hilbert--Schmidt norms and operator norms on
the other factors. The identity with the integral follows first for
finite Fourier sums by inversion, then by $L^2$ density. On the group
side two factors convolve into $L^\infty$ and the rest are in $L^1$.
On the dual side two sequences use Cauchy--Schwarz and all others
are bounded. This also proves absolute convergence.

Omit the first sequence. The sum of the products of the remaining
sequences is at most one since at least two remain. Thus
$d_{\pi_0}^{1-k/2}v_1(\pi_0)\ge1-\eta$ for some $\pi_0$, the positive
supremum being attained by square summability. For $1-\eta>1/\sqrt2$
we must have $d_{\pi_0}=1$. Keeping just factors $1,i$ in the upper
bound gives $\langle v_1,v_i\rangle\ge1-\eta$ for $i>1$. Hence
$\|v_i-\one_{\{\pi_0\}}\|_2\le2\sqrt{2\eta}$ for all $i$.
Taking $\chi=\overline{\pi_0}$ and $a_i$ the phase of the corresponding
coefficient gives $\|g_i-a_i\chi\|_2^2\le8\eta$.

\emph{Distances.}
The triangle inequality, changing modulus first and then phase on
the uniform coset, bounds $D_i$ by $h(\rho_i,U_{C_i})+\sqrt{8\eta}$.
For $p\ge2$, $|a^{2/p}-b^{2/p}|^p\le|a-b|^2$ on nonnegative scalars.
For $0<p<2$, the mean value estimate
\[
 |a^{2/p}-b^{2/p}|\le(2/p)|a-b|(a^{2/p-1}+b^{2/p-1})
\]
and H\"older with exponents $2/p$ and $2/(2-p)$ after taking $p$th
powers give an $O_p(\|a-b\|_2)$ bound in $L^p$ for nonnegative unit
$L^2$ functions. The phase term uses $L^2$ on a probability space
and the pointwise bound two. These arguments prove \eqref{square}.
In particular for $1\le p\le2$ one has, uniformly,
\begin{equation}\label{mazur}
 \|f-F\|_p\lesssim\|M_p f-M_p F\|_2
\end{equation}
for unit vectors. Indeed the modulus error in $L^2$ is at most the
right side, and the phase error weighted by $|F|^{p/2}$ is at most
twice that side in $L^2$.

\emph{Converse.}
Fix any matching family and remove the constant phases. In coset
coordinates write
$z_i(u)=|C_i|^{1/p_i} f_i(t_{i-1}^{-1}ut_i)/(a_i\chi(u))$ and
$m_i=\int_K z_i$ with Haar probability. Then $|m_i|\le1$ and
\begin{equation}\label{scalar}
 1-\re m_i\lesssim_{p_i}D_i^2,\qquad |1-m_i|\lesssim_{p_i}D_i.
\end{equation}
Indeed, for $p>1$,
\[
 0\le |z|^p/p+1-1/p-\re z\le C_p |M_p z-1|^2 .
\]
Use Taylor expansion at one, comparison at infinity, and compactness
elsewhere. Integrate and add the off-coset mass divided by $p_i$.
The second bound follows by $|1-m_i|^2\le2(1-\re m_i)$.

Let $d_*=\max_i D_i$. We may assume $d_*\le1$. Split each input
into its coset and exterior parts. A single exterior factor gives
zero, since the other cosets force the missing one. Terms with at
least two exterior factors are $O_{\pp}(d_*^2)$ by the forward
inequality already proved, since their norms are at most $D_i^{2/p_i}$
and $1/p_i+1/p_j>1$ for distinct indices. The all-interior term,
after removal of the model phases, is $\E_Q\prod z_i$ in the $K$
coordinates. Expand $z_i=1+(z_i-1)$. Every proper subset is independent
under $Q$, hence contributes $\prod_{i\in S}(m_i-1)$. Take real parts
in the linear terms and use \eqref{scalar} in all these estimates.
For the product of all errors use Young on $K$ and the preceding
power estimates, which give $\|z_i-1\|_{p_i}\lesssim_{p_i}
d_*^{\min(1,2/p_i)}$. The exponents sum to at least two, since at
most one $p_i$ exceeds two. This proves \eqref{converse}.

\emph{Norm and sharpness.}
For $p_k=r'$ take $f_k(x)=\Delta(x)^{-1/r'}h(x^{-1})$ with
$\|h\|_{r'}=1$. This is an isometry and $b_k=1/r'$, giving the pairing
$\int uh$. Apply it first to absolute values and nonnegative test
functions to obtain existence and the norm bound, then to a norming
functional for the complex output.

On the two-element group with counting measure let all other factors
be normalized constants. In position $i$ use $(1+t,1-t)$ normalized
in $L^p$, $p=p_i$. Then
\[
 1-\eps=\left(\frac{(1+t)^p+(1-t)^p}{2}\right)^{-1/p}
       =1-\tfrac12(p-1)t^2+O_p(t^4).
\]
The modulus distance to a full-support model is of order $|t|$,
and singletons stay a fixed distance away. Next take all other
factors to be point masses at $e$ and use
$((1-t)^{1/p},t^{1/p})$ in position $i$. Now $\eps\sim t/p$ and
the distance to the only possible nearby support is at least $t^{1/p}$,
with exterior mass $t$. The two examples prove all the asserted powers.
\end{proof}

\section{Reverse convolution with modular weights}\label{reverse}

\begin{theorem}\label{rev}
Let $G$ be arbitrary, $n\ge2$, $0<p_i<1$ for $1\le i\le n$, and
$1/r=\sum_i1/p_i-(n-1)$. For nonnegative unit inputs define $u$ by
\eqref{out} with the same $b_j$ as in \eqref{weighted}. Then
$B=\|u\|_r\ge1$, allowing infinity. If $B\le1+\eps$ for sufficiently
small $\eps$, there is a chain $C_i=t_{i-1}^{-1}Kt_i$, $t_0=e$,
with $K$ compact open and $C=Kt_n$, such that, writing
$V_{A,s}=|A|^{-1/s}\one_A$,
\begin{align}
 \|f_i^{p_i/2}-V_{C_i,2}\|_2+\|f_i-V_{C_i,p_i}\|_{p_i}
    &\lesssim_{\pp}\sqrt\eps,\qquad
 \int_{C_i^c}f_i^{p_i}\lesssim_{\pp}\eps^{p_i/r},\label{inrev}\\
 \|(u/B)^{r/2}-V_{C,2}\|_2&\lesssim_{\pp}\sqrt\eps,\label{outroot}\\
 \TV((u/B)^r,U_C)+\|u/B-V_{C,r}\|_r&\lesssim_{\pp}\eps .
 \label{outrev}
\end{align}
Equality occurs precisely for $f_i=V_{C_i,p_i}$ on matching chains.
All the powers in \eqref{inrev}--\eqref{outrev} are optimal.
\end{theorem}

\begin{proof}
Use Tonelli to define $u$ as the density of the ordered product
pushforward of the weighted input measures. If $B$ is finite it is
positive, since those measures are nonzero. Set $k=n+1$ and define
\[
 \rho_i=f_i^{p_i}\quad(i\le n),\qquad
 \rho_k(x)=\Delta(x)^{-1}(u(x^{-1})/B)^r .
\]
Inversion normalizes the last density. Take the deletion laws for
product $e$, with $r_i=J_i\prod_{j\ne i}\rho_j$. Under $R_k$,
$0<u(X_1\cdots X_n)<\infty$ almost surely. Indeed the input product
law is equivalent to the product of the weighted input measures, and
the latter assigns zero to the preimages of $\{u=0\}$ and of Haar
null sets. In particular $R_k\ll R_i$.

Write $\alpha_i=1/p_i-1$. The key identity is
\begin{equation}\label{revkl}
 \E_{R_k}\prod_{i\le n}(r_k/r_i)^{\alpha_i}=B.
\end{equation}
On the positive-density set of $R_k$ the integrand including its
density is $\prod_{j\le k}r_j^{\theta_j}$, where
$\theta_i=-\alpha_i$ for $i\le n$, $\theta_k=1/r$.
Their sum is one, so the same Jacobian identity holds. The factor
$\rho_k^{1-1/r}\Delta(X_k)^{b_k}$ reduces to
$(u(X_k^{-1})/B)^{r-1}$. Thus the integral equals
$\int_{\{0<u<\infty\}}u(u/B)^{r-1}=B$. This calculation avoids
negative powers at zeros. Taking logarithms by Jensen yields
\[
 0\le\sum_{i\le n}\alpha_i\KL(R_k\mid R_i)\le\log B .
\]
The negative parts are integrable as in Lemma~\ref{gibbs}, and the
positive part of the sum is integrable by \eqref{revkl}.

Take $P=R_k$ and $d^2=\log B/(2\min_i\alpha_i)$ in Lemma~\ref{chain}.
Inverting the last coordinate recovers the output on $C$. The power
estimate in the proof of Theorem~\ref{young} applies also for
$0<p_i<1$. This proves the norm bounds in \eqref{inrev} and
\eqref{outroot}, with initial exterior masses $O_{\pp}(\eps)$.
Restrict factor $i$ to $C_i^c$ and all other inputs to their cosets.
The resulting convolution $v$ satisfies $0\le v\le u\one_{C^c}$ by
the matching rule. The lower bound already proved and homogeneity give
\[
 \left(\int_{C_i^c}f_i^{p_i}\right)^{r/p_i}
 \prod_{j\ne i}\left(\int_{C_j}f_j^{p_j}\right)^{r/p_j}
 \le\|v\|_r^r\lesssim_{\pp}\eps .
\]
This gives the input tail in \eqref{inrev}. For the converse equality
statement, the product of independent coset probabilities is uniform
on $C$. The total mass after weighting the model inputs is
\[
 \prod_{i=1}^n |C_i|^{1-1/p_i}
       \big(\Delta(t_i)/\Delta(t_{i-1})\big)^{b_i}
 = |C|^{1-1/r}
\]
by telescoping, so their convolution is $V_{C,r}$.

For \eqref{outrev}, put
$z_i(u')=|C_i|^{1/p_i} f_i(t_{i-1}^{-1}u't_i)$ on $K$ and
$v_i=\min(z_i,2)$. Use Haar probability on $K$. From \eqref{inrev}
and comparison with $|z_i^{p_i/2}-1|^2$,
\[
 \|v_i-1\|_2\lesssim_{\pp}\sqrt\eps,\qquad
 \int_{\{z_i>2\}}z_i^{p_i}\lesssim_{\pp}\eps,\qquad
 \int v_i^{p_i}=1+O_{\pp}(\eps).
\]
On $[0,2]$, $|s^{p_i}-1-p_i(s-1)|\lesssim_{p_i}(s-1)^2$, hence
$\int v_i=1+O_{\pp}(\eps)$. Expand the convolution of the $v_i$
around their means. Every term with a constant and a centered factor
vanishes. The fully centered term is $O_{\pp}(\eps)$ uniformly by
two $L^2$ norms and the remaining $L^1$ norms. The truncated inputs
give a lower bound on $u$. By the same normalization as for equality,
$|C|^{1/r}u/B\ge1-O_{\pp}(\eps)$ on $C$.
The missing mass relative to $U_C$ is therefore $O_{\pp}(\eps)$,
proving the total variation bound. For densities $a,b$ the mean
value estimate for $s^{1/r}$ followed by H\"older with exponents
$1/r,1/(1-r)$ yields
$\|a^{1/r}-b^{1/r}\|_r\lesssim_r\|a-b\|_1$. This proves the rest
without a triangle inequality for quasi-norms.

For the full-support perturbation from Section~\ref{forward},
$B-1=(1-p_i)t^2/2+O_{p_i}(t^4)$. For the point-mass perturbation,
$B^r=(1-t)^{r/p_i}+t^{r/p_i}$, with $r<p_i$. Thus
$B-1\sim t^{r/p_i}/r$, the input tail is $t$, and the normalized
output tail is asymptotic to $t^{r/p_i}$. The value of $u/B$ at the
identity changes by order $B-1$. This proves sharpness.
\end{proof}

\section{Fourier stability in the Plancherel trace}\label{fourier}

We return to unimodular $G$ for the rest of the paper. For a compact
group with probability Haar measure the norm used here is
$\|Tf\|_q^q=\sum_{\pi}d_\pi\tr|\widehat f(\pi)|^q$ for finite $q$.
Even when $f$ is a model, its nonzero blocks need not be
one-dimensional. For example the nontrivial character on the
alternating subgroup of $S_3$, extended by zero, has no contribution
from either linear representation of $S_3$.

\subsection{Transfer to the fourth moment}
For $g^*(x)=\overline{g(x^{-1})}$ we have
\begin{equation}\label{fourth}
 \|Tg\|_4^4=\|g^**g\|_2^2=\Lambda(g^*,g,g^*,g)
 \qquad (g\in L^{4/3}).
\end{equation}
Here $g^**g$ denotes convolution of $g^*$ with $g$. The identity on
$C_c(G)$ follows from Plancherel and self-adjointness of the
convolution. The contractions and Young's inequality give the
extension by density. If $\|g\|_{4/3}=1$ and $\|Tg\|_4^4\ge1-\delta$,
Theorem~\ref{young} applied to the fourth factor gives
$d_2(M_{4/3}g)^2\lesssim\delta$ for small $\delta$, with a specific
model. Indeed any two-sided translate can be written as a right coset
by conjugating the subgroup and character together.

\begin{lemma}\label{harnack}
For $f$ as in Theorem~\ref{hy}, set $g=(\sgn f)|f|^{3p/4}$. Then
$\|g\|_{4/3}=1$ and $1-\|Tg\|_4\le D/\beta(p)$.
\end{lemma}
\begin{proof}
First take $f$ simple with support of finite measure. Take a unit
$H=V|H|\in L^p(\M,\tau)$ with finite spectral resolution of $|H|$
on a support of finite trace. In the strip $1/2<\re z<1$ use
\[
 f_z=(\sgn f)|f|^{pz},\qquad H_z=V|H|^{pz},\qquad
 \Phi(z)=\tau((Tf_z)H_z),
\]
where zero powers at the zero spectral value are interpreted as zero.
This is analytic by finite expansion. At $x=\re z$ the two inputs
are unit vectors of exponent $1/x$. The Hausdorff--Young inequality
and tracial H\"older give $|\Phi|\le1$.

The map $w=\exp(2\pi i(z-1/2))$ sends the strip onto the upper
half-plane, taking $3/4$ to $i$. The disk coordinate $(w-i)/(w+i)$
at $s=1/p$ has modulus
$\rho=|\cos\phi-\sin\phi|/(\cos\phi+\sin\phi)$.
Harnack's inequality for $1-\re\Phi$ gives
\[
 1-\|Tg\|_4\le 1-\re\Phi(3/4)
 \le\frac{1+\rho}{1-\rho}(1-\re\Phi(s))
 =\beta(p)^{-1}(1-\re\Phi(s)).
\]
The supremum of $\re\Phi(s)$ over the indicated $H$ is $\|Tf\|_q$.
Indeed a norming dual element may be truncated spectrally away from
zero and infinity, approximated by step functions in its absolute
value and renormalized. These truncations have finite trace support.
Finally approximate $f$ by unit simple functions in $L^p$.
The power map to $g$ is continuous into $L^{4/3}$ by the modulus
power estimates and phase comparison, or by convergence in measure
and $L^1$ convergence of the $p$th powers of the moduli.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hy}]
Since $1-u^4\le4(1-u)$ on $[0,1]$, we may take
$\delta=4D/\beta(p)$ in \eqref{fourth}. The identity
$M_{4/3}g=M_p f$, \eqref{mazur} and the Fourier contraction prove
\eqref{hybound}. For \eqref{HYmodel} the transform is
\begin{equation}\label{proj}
 TF_p=a|K|^{1/q}P\lambda_t,\qquad
 P=|K|^{-1}\int_K\chi(u)\lambda_u\,du .
\end{equation}
The operator $P$ is a self-adjoint projection and
$\tau(P)=\|P\|_2^2=|K|^{-1}$ by Plancherel, proving equality.

\emph{Normalization.}
Right translation and a scalar phase reduce a given model to
$|K|^{-1/p}\chi\one_K$. We may arrange $|K|=1$. Indeed under
$dx\mapsto b\,dx$ the trace becomes $\tau/b$, the unit input is
scaled by $b^{-1/p}$, and its transform by $b^{1/q}$. All the
distances and the deficit are unchanged. Now $\tau(P)=1$ and
\[
 \|Tf\|_q\ge\re\tau(P Tf)=\re\int_K f\overline\chi .
\]
This pairing follows by Plancherel on $L^p\cap L^2$ and then
approximation. Estimate \eqref{scalar} proves the converse for any
model.

\emph{The second-order bound.}
Fix $p$ and use the model from \eqref{hybound} in this normalization.
Put $m=\int_K f\overline\chi$. We have $|1-m|=O_p(\sqrt D)$.
Adjust the global phase by $O_p(\sqrt D)$ to make $m\ge0$.
This preserves the bounds in \eqref{hybound} up to constants, and
$1-m=O_p(D)$ by \eqref{scalar}. Set $X=Tf$,
$X_0=T(f\one_K)$ and $Y=X-X_0$. Then
\begin{align*}
 &\|X-P\|_q=O_p(\sqrt D),\qquad \|Y\|_q=O_p(D^{1/p}),\\
 &\tau(PY)=0,\qquad PX_0=X_0P=mP.
\end{align*}
The last assertion follows from $P\lambda_u=\lambda_uP=
\overline{\chi(u)}P$ for $u\in K$. Orthogonality of the two corners
gives
\[
 \|X_0\|_q^q=m^q+\|X_0-mP\|_q^q=m^q+O_p(D^{q/2}).
\]

We use the following consequence of Ricard and Xu
\cite[Theorem 2]{RX}. For unit $Z,H$ in tracial or scalar $L^p$,
$1<p\le2$, and a real norming functional $\ell$ at $Z$,
\begin{equation}\label{convex}
 (p-1)\|H-Z\|_p^2\le2(1-\ell(H)).
\end{equation}
Indeed their midpoint inequality gives convexity of
$\|Z+t(H-Z)\|_p^2-(p-1)t^2\|H-Z\|_p^2$ by continuity.
The right derivative at zero is at least $2\ell(H-Z)$.
Comparison with the chord to $t=1$ proves \eqref{convex}.

Take $H$ a unit dual element with $\tau(XH)=\|X\|_q$. Use
$Z=P$, $\ell(H)=\re\tau(PH)$ and write $a_0=\|H-P\|_p$.
Then
\[
 1-\re\tau(PH)=D+(m-1)+\re\tau((X-P)(H-P))
 \le D+O_p(\sqrt D)a_0.
\]
By \eqref{convex} we have $a_0=O_p(\sqrt D)$. Thus
\[
 m\le\|X\|_q\le\|X_0\|_q+|\tau(Y(H-P))|
 \le m+O_p(D^{q/2}+D^{1/p+1/2}).
\]
Since $q/2\ge1/p+1/2$, applying \eqref{convex} on $G$ with
$Z=\chi\one_K$, $H=f$ gives
$(p-1)d_p(f)^2/2\le1-m\le D+O_p(D^{1/p+1/2})$.

\emph{Sharpness.}
On the two-element group with probability Haar measure, normalize
$(1+t,1-t)$ in $L^p$. Its Fourier norm is
\[
 \frac{(1+|t|^q)^{1/q}}{(((1+t)^p+(1-t)^p)/2)^{1/p}}
   =1-\tfrac12(p-1)t^2+o_p(t^2).
\]
Taking moduli gives $d_p(f)=|t|+o_p(|t|)$ since singleton models
stay away and the constant model attains the modulus bound. This
proves optimality of the coefficient and norm power. For the
point-mass perturbation with counting measure the Fourier norm is
$(1-t)^{1/p}+O_p(t^{2/p})$, by averaging the $q$th powers of the
sum and difference. Thus the tail power is optimal. Finally hold
$0<t<1$ fixed in the first example. The distance of $M_p f$ from the
models stays positive at both endpoints. The ratio has deficit
$O(p-1)$ as $p\downarrow1$ and $O(2-p)$ as $p\uparrow2$, by
exponential decay of $t^q$ at the first endpoint and smoothness at
the second. This proves the claimed orders.
\end{proof}

\subsection{Adjoint and entropy consequences}

\begin{corollary}\label{adjoint}
Use the adjoint under the pairing $\tau((Tf)H^*)$. If
$\|H\|_{L^p(\M,\tau)}=1$ and $\|T^*H\|_q\ge1-\eps$, then for
sufficiently small $\eps$ there is a projection as in \eqref{proj}
with $\|H-a|K|^{1/p}P\lambda_t\|_p\lesssim_p\sqrt\eps$.
These models give equality.
\end{corollary}
\begin{proof}
Take a unit $f$ attaining the real pairing with $T^*H$. Its deficit
is at most $\eps$. Apply \eqref{hybound} and normalize as above.
In that normalization use $H^*$ in the argument for $a_0$, replacing
$D$ in the pairing identity by $1-\re\tau(XH^*)\le\eps$. This gives
$\|H-P\|_p=O_p(\sqrt\eps)$ there. The right translation and phase act
on $H$ by the same right unitary and phase as on $Tf$, and a change
of Haar scale by $b$ multiplies $H$ by $b^{1/p}$. Undoing the changes
gives the statement. The displayed models pair to one with $TF_p$.
\end{proof}

\begin{corollary}\label{entfourier}
Suppose $\|v\|_2=1$ and $v\in L^{p_0}$ for some $1<p_0<2$. If both
entropy terms below converge absolutely, then for an absolute $c_0>0$
\[
 -\int |v|^2\log|v|^2-\tau(|Tv|^2\log |Tv|^2)
       \ge c_0\min\{1,d_2(v)^2\}.
\]
\end{corollary}
\begin{proof}
Use $f=v/\|v\|_p$ with $p\uparrow2$. Since $Tv\in L^{p_0'}$,
one-sided differentiation at two is justified in each scalar
spectral integral by the given extra moment at one end and absolute
logarithmic integrability at the other. As $dq/dp=-1$ at two,
$D/(2-p)$ tends to one quarter of the left side. Moreover
$M_p f\to v$ in $L^2$ by dominated convergence.
Use \eqref{hybound} where $D\le c\beta(p)$ and the opposite lower
bound otherwise. The model family is closed. Distinct supports are
separated by \eqref{metrics} and the coset separation in
Lemma~\ref{chain}, distinct characters on a common support are
orthogonal after translation, and the scalar phases form a compact set.
\end{proof}

\section{Graph integrals and conservation of characters}\label{graphs}

Let $\G=(V,E)$ be finite, simple and two-vertex-connected, with
at least three vertices. Orient its edges arbitrarily and root it at $o$.
Suppose $\alpha$ is in the relative interior of the spanning-tree
polytope. Equivalently
\begin{equation}\label{tree}
 \alpha_e=\sum_{T\ni e}w_T,\qquad w_T>0,\qquad\sum_T w_T=1 ,
\end{equation}
where all spanning trees occur. Indeed the mean of the tree indicators
is a relative interior point. Extend the segment from that mean to an
interior point slightly beyond the latter and take a convex combination.
Conversely a positive combination lies in no proper face.
Every edge is in some tree and omitted from another. Put $p_e=1/\alpha_e$.
For $\|f_e\|_{p_e}=1$ define
\[
 \BB=\int_{G^{V\setminus\{o\}}}
       \prod_{e=(u,v)}f_e(x_u^{-1}x_v)\prod_{v\ne o}dx_v,\qquad x_o=e_G .
\]
These are Brascamp--Lieb type forms. The edge maps need not be
homomorphisms, unlike the setting of \cite{CLL}.

\begin{theorem}\label{graph}
We have $|\BB|\le1$. If $|\BB|\ge1-\eps$ for sufficiently small
$\eps$, there exist a compact open subgroup $K$, elements $t_v$ with
$t_o=e_G$, phases $a_e$ and continuous characters $\chi_e:K\to\T$
such that the following models satisfy the indicated conservation rule:
\begin{align}
 F_e(t_u^{-1}zt_v)&=|K|^{-1/p_e}a_e\chi_e(z)\quad(z\in K),
       \qquad F_e=0\text{ elsewhere},\label{edge}\\
 \prod_{e\text{ entering }v}\chi_e&=\prod_{e\text{ leaving }v}\chi_e
       \quad(v\in V).\label{flow}
\end{align}
For every edge, $\|M_{p_e}f_e-M_{p_e}F_e\|_2^2\lesssim_{\G,\alpha}\eps$.
The norm and tail powers of \eqref{square} follow and are optimal.
These models give exactly all equality cases.
\end{theorem}

\begin{proof}
Fix weights in \eqref{tree}. For a tree $T$ use its edge differences
$y_e=x_u^{-1}x_v$ as coordinates, solving from the root. Each step
preserves Haar measure by unimodularity. Thus
$r_T=\prod_{e\in T}|f_e(y_e)|^{p_e}$ is a probability density and
$\prod_T r_T^{w_T}=\prod_e |f_e(y_e)|$. Lemma~\ref{gibbs} proves
the bound and gives a law $P$ with
$h(P,R_T)\lesssim_{\G,\alpha}\sqrt\eps$ for every tree.

Traverse any simple cycle, inverting the differences and reference
laws of backwards edges. Its product is the identity. After deleting
one edge the remaining path extends to a spanning tree. The projection
of the corresponding tree law onto the cycle is precisely the
deletion law of that edge. Thus Lemma~\ref{chain}, with the projection
of $P$ as center, gives the cosets and the estimates \eqref{local}
and \eqref{root} on each cycle. On reversing an edge we invert its
coset. Cosets on shared edges agree by total variation separation.
At any vertex every two incident edges lie on a common cycle, since
the graph with that vertex removed is connected. The left stabilizers
of outgoing cosets and right stabilizers of incoming cosets therefore
coincide at the vertex, say with $K_v$.

For each edge compare $P$ with a tree containing it. The probability
of missing its coset is $O_{\G,\alpha}(\eps)$. A union bound selects
a single realization $x_v=t_v$ satisfying all constraints. Along the
edges, conjugacy of the stabilizers then gives $K_v=t_v^{-1}K_ot_v$.
This proves the support assertion with $K=K_o$. Replacing the laws
on any one tree by uniform coset laws gives precisely the vertex law
$Q$ of $x_v=k_vt_v$, with independent Haar $k_v\in K$ except at the
root, where $k_o=e_G$. This follows recursively along the tree.
Affinity multiplication as in Lemma~\ref{chain} gives
$h(P,Q)\lesssim_{\G,\alpha}\sqrt\eps$.

Put $g_e(z)=\sgn f_e(t_u^{-1}zt_v)$. As in \eqref{phase}, the
product of $g_e(k_u^{-1}k_v)$ is within $O_{\G,\alpha}(\sqrt\eps)$ of
a constant phase in $L^2$. Simultaneously left multiply all $k_v$ by
a fresh Haar element. This preserves differences and makes all vertices
independent Haar, including the root. Fix an edge and condition on all
other vertices except its endpoints. Since the graph is simple the
remaining phase factors separate as $A(x)B(y)$ of unit modulus.
Averaging the squared error gives a choice of the conditioning with
\[
 1-O_{\G,\alpha}(\eps)
 \le\left|\int_{K^2} A(x)g_e(x^{-1}y)B(y)\,dx\,dy\right|
 \le\sup_\pi\|\widehat g_e(\pi)\|_{\op}.
\]
Here and in this computation $K$ has probability Haar measure. The
upper bound is Cauchy--Schwarz applied to $A*g_e$ and Plancherel.
As in \eqref{pw}, $\|\widehat g_e(\pi)\|_{\op}\le d_\pi^{-1/2}$
and the positive supremum is attained. We obtain a one-dimensional
coefficient of modulus $1-O_{\G,\alpha}(\eps)$, hence an approximation
by $a_e\chi_e$ in $L^2$ with error $O_{\G,\alpha}(\sqrt\eps)$.

The product of these character phases is still close to the same
constant by telescoping. Its mean would be zero by independence if
any vertex had a nontrivial net character. This proves \eqref{flow}
and, with the modulus bounds, the estimate. Conversely all model tree
laws agree and the phase is constant by \eqref{flow}. The two
perturbations in Section~\ref{forward} apply to one edge. In the
point-mass example the other edges still connect all vertices, as
required to force the missing difference.
\end{proof}

For a cycle, \eqref{flow} recovers one common character along the
traversal. For the complete graph on four vertices uniform tree weights
give $p_e=2$ on all six edges. The simplicity assumption matters.
On two parallel edges with the same orientation and exponent two,
any unit $f,\overline f$ give equality. In particular the normalized
pair of values $(1+t,1-t)$ for $0<t<1$ need not have constant modulus.
On a bridge the exponent is one and arbitrary probability densities
are possible. Two cycles meeting only at a cut vertex can use different
subgroups by rooting at that vertex.

\section{The first two Fourier support products}\label{support}

Use the trace convention of Section~\ref{intro}. Let $0\ne f\in L^2(G)$,
$A=\{f\ne0\}$, and let $E$ be the right support projection of $Tf$,
that is, $\one_{(0,\infty)}(|Tf|)$. Assume $|A|,B=\tau(E)$ finite
and put $s=|A|B$. On a compact group with probability Haar measure
$B=\sum_\pi d_\pi\rk\widehat f(\pi)$. This rank weighting is essential.
Define the subgroups
\[
 H=\{h:f(\cdot h)\in\T f\},\qquad J=\{j:f(j\cdot)\in\T f\}.
\]
The equality problem at product one is classical, including in
the setting of Kac algebras \cite{LW}. Our proof uses the translate
space viewpoint of Goldstein, Guralnick and Isaacs \cite{GGI}
and is related to the support refinements in \cite{CFL}.

\begin{theorem}\label{uncertain}
We have
\begin{equation}\label{strongsupport}
 (|A|+|H|)B\ge2,\qquad (|A|+|J|)B\ge2.
\end{equation}
If $s<3/2$, the following list is exhaustive up to left translation
and nonzero scalar multiplication. In both cases $K$ is compact open
and $\chi$ is a continuous character of $K$.
\begin{enumerate}
\item $s=1$ and $f=\chi\one_K$.
\item $s=4/3$ and $f=\chi(\one_{aH_0}-\one_{bH_0})$, where $H_0$
is open of index three in $K$, and $aH_0,bH_0$ are distinct left
cosets in $K$.
\end{enumerate}
Every listed function has the indicated product. Normality of $H_0$
is unnecessary. The endpoint $3/2$ occurs for $\delta_0-\delta_1$
on $\Z/4\Z$.
\end{theorem}

\begin{proof}
\emph{Local dimension.}
Let $W$ be the closed linear span of the left translates of $f$.
Under Plancherel, $TW=L^2(\M,\tau)E$. To see this, if $Y$ is
orthogonal to all $\lambda_g Tf$, the normal functional
$Z\mapsto\tau(Z(Tf)Y^*)$ vanishes on the linear span of the
$\lambda_g$, hence on $\M$. Thus $(Tf)Y^*=0$. Use polar
decomposition and invert $|Tf|$ on $[1/m,m]$, then pass to the
limit to get $YE=0$. Conversely $YE=0$ implies orthogonality.

For $w\in W$, $Tw=(Tw)E$ is in $L^1(\tau)$ by Cauchy--Schwarz.
The continuous representative
\[
 w(x)=\tau((Tw)\lambda_x^*)=\langle Tw,\lambda_x E\rangle_{L^2(\tau)}
\]
agrees with $w$ by testing against $C_c(G)$ and applying Plancherel.
Continuity follows from continuity of normal coefficients of the
regular representation. Consequently for any orthonormal basis
$(w_j)$ of $W$,
\begin{equation}\label{diag}
 \sum_j |w_j(x)|^2=\|\lambda_x E\|_2^2=B.
\end{equation}
The same applies to $f^*$ because the two support projections have
equal trace. Integration bounds the dimension of any subspace of $W$
supported in $D$ by $B|D|$. In particular $s\ge1$.

There is nothing to prove for $s\ge2$. For $s<2$, continuity of
translations in $L^1$ gives $B|A\cup gA|<2$ near $e$. Thus $f$
and its translate are proportional there, making $J$ open. This
subgroup is closed, and $|f|$ is constant on each $Jx$, pointwise
for the continuous representative. A nonzero value and $|A|<\infty$
give $|J|<\infty$, so $J$ is compact. Applying the same reasoning
to $f^*$ gives compact open $H$. The translation phases are continuous
characters, by evaluation at a nonzero point. Put $a=|H|$, $b=|J|$.
Now $A$ is both a union of $m=|A|/a$ cosets $xH$ and a union of
$n=|A|/b$ cosets $Jx$.

\emph{A finite sampling argument.}
Use columns $xH\in X=G/H$, rows $gJ\in R=G/J$, and entries
$\overline{f(g^{-1}x)}$. Representative changes only multiply rows
and columns by phases. Each column has $n$ nonzero entries and each
row has $m$. No distinct columns are proportional, by the definition
of $H$ and translation invariance of the $L^2$ norm. The column at
$xH$ is the left translate $L_x f^*$ in the variable $g$. Functions
in their closed span have fixed right $J$ covariance. Multiplying
representative values by $\sqrt b$ identifies this space isometrically
with a subspace of $\ell^2(R)$. Its projection $P$ has diagonal
$bB$ by \eqref{diag} for $f^*$. Left translation preserves this
projection up to the corresponding permutation and diagonal phases.

Here is the finite part of the determinantal measure construction
\cite{Lyons}. For a finite row set $S$, compress to $P_S$, a positive
contraction. There is a random $D\subset S$ with
$\Pr(U\subset D)=\det P_U$ for every $U\subset S$. In fact, form
the isometry with block rows $P_S^{1/2}$ and $(I-P_S)^{1/2}$.
Choose $|S|$ rows with probabilities equal to squared absolute minors,
retaining in $D$ just the indices from the upper block. Cauchy--Binet
gives total probability one and generating function
\[
 \E\prod_{j\in D}z_j=
 \det\big(I+P_S^{1/2}\operatorname{diag}(z_j-1)P_S^{1/2}\big).
\]
Expansion in the $z_j-1$ proves the inclusion formula. Thus restrictions
are consistent and the laws are invariant under the row action. If
a nonzero column combination is supported on $U\subset S$, the
compression $P_U$ has eigenvalue one, so
$\Pr(D\cap U=\varnothing)=\det(I-P_U)=0$.

Let $S_x$ be the support of column $x$ and write
$p(x,r)=\Pr(D\cap S_x=\{r\})$. The number of hits is at least one
and has mean $nbB=s$, so $\sum_r p(x,r)\ge2-s$.
For fixed $r$ consider the union of the supports of the $m$ incident
columns. Two distinct columns cannot both be hit only at $r$ with
positive probability, since a nonzero combination eliminating that row
would be missed. Thus $\sum_xp(x,r)\le bB$. By translation invariance
and unimodularity,
\begin{align*}
 b(2-s)&\le b\sum_{r\in R}p(H,r)=\int_G p(H,gJ)\,dg\\
 &=\int_G p(g^{-1}H,J)\,dg=a\sum_{x\in X}p(x,J)\le abB .
\end{align*}
This proves the first inequality of \eqref{strongsupport}. Apply it
to $f^*$ to obtain the other. Only finite row sets were sampled.

\emph{Two nonzero coordinates.}
For $s<3/2$, \eqref{strongsupport} gives $s\ge2m/(m+1)$, so $m\le2$.
If $m=1$, the right covariance gives the first model, with product
one by \eqref{proj}. Suppose $m=2$. Embed $W$ in $\ell^2(X)$ using its
fixed right $H$ covariance and scale $\sqrt a$. Its projection has
diagonal $aB=s/2$. Each left translate of $f$ has two nonzero
coordinates. Join these by an edge. The resulting graph is vertex
transitive. Within a component the orthogonal complement of the
span of the edge vectors has dimension at most one, since along each
edge orthogonality determines either endpoint value from the other.
Different components give orthogonal summands. The complement
projection has constant positive diagonal $1-s/2$. Thus each
component is finite, has complement of dimension one, and its size
$N$ satisfies $N(1-s/2)=1$. In particular $N<4$.

Translate so that the support is in the component containing $H$.
This component is $K/H$ for its setwise stabilizer $K$, since $gH$
lies in it exactly when $g$ preserves it. Being a finite union of
$H$ cosets, $K$ is compact open. If $N=2$ the edge span is a line,
so $f$ is an eigenfunction of all left translations on $K$ and
hence a multiple of a character there. This contradicts $[K:H]=2$
by the definition of $H$.
Thus $N=3$ and $s=4/3$. The one-dimensional orthogonal complement
inside the three-coordinate space is invariant under $K$. Lift a
generator to $K$ with the prescribed covariance. This continuous
translation eigenfunction is a scalar times a character $\chi$, as
is seen by evaluation at the identity. The quotient $f/\chi$ is
constant on each $H$ coset and is orthogonal to constants, so its
two nonzero values are opposite.

Conversely, the translates on $K$ of an index-three model span
$\chi$ times the zero-sum space on three points. Indeed the orbit of
a pair under a transitive action on three points gives a connected
graph. Translates on distinct left cosets of $K$ are orthogonal.
Integrating \eqref{diag} on $K$ gives $B|K|=2$, as claimed.
The endpoint example has two nonzero coordinates and three nonzero
Fourier coefficients out of four.
\end{proof}

\section{Dependent products on finite groups}\label{finite}

Write $H$ for discrete entropy and use natural logarithms throughout.
Here the laws used for deletion are the true marginals. This allows
a leading coefficient without dependence on the number of factors.

\begin{theorem}\label{coupled}
Let $X_1,\ldots,X_k$ have any joint law on a finite group, $k\ge3$.
Write $Z=X_1\cdots X_k$, $\mu_i=\law(X_i)$ and $\nu=\law(Z)$. Put
\[
 \Delta_i=H(Z)+\sum_{j\ne i}H(X_j)-H(X_1,\ldots,X_k),
 \qquad d_i=\sqrt{\Delta_i/2},\qquad d=\max_i d_i .
\]
Then $\Delta_i\ge0$. If $d\le1/4096$, there are matched cosets
$C_i=K_{i-1}a_i=a_iK_i$ satisfying
\begin{equation}\label{one}
 \mu_i(C_i^c)\le400d^2,\qquad \TV(\mu_i,U_{C_i})\le d_i+5000d^2 .
\end{equation}
When all marginals coincide, the cosets coincide and are of the form
$aK=Ka$. The leading coefficient one is optimal even in that case.
All constants are independent of $k$ and the group order.
\end{theorem}

\begin{proof}
The map from the input tuple to $(Z,X_{-i})$ is bijective. For its
joint law $P$ on the full constraint, use the true marginal deletion
laws. Then
\[
 \Delta_i=\KL(P\mid R_i)
 =\KL\Big(\law(Z,X_{-i})\,\Big|\,\nu\otimes\bigotimes_{j\ne i}\mu_j\Big).
\]
Thus Lemma~\ref{chain} applies. In the common-marginal case the
defect is total correlation plus $H(Z)-H(X_1)$, where total
correlation means $\sum_jH(X_j)-H(X_1,\ldots,X_k)$.
Coset separation and matching imply the assertion about $aK$.

To avoid a sum over $k$, fix a consecutive triple containing $i$.
Under $R_i$ the completion falls outside $C_i$ with probability
at most $(20+\sqrt2)^2d^2\le470d^2$, by comparison with the true
marginal under $P$. In the notation of Lemma~\ref{chain}, $w$ is
independent of the other two factors of the triple. They are in
their cosets with probability at least $1-800d^2$.
If $w\notin C_A C_B C_C$, those two successes force a failed
completion. The probability of such $w$ is therefore at most
$470d^2/(1-800d^2)\le500d^2$.

For each remaining $w$ choose representatives in the three cosets
with that product. Conjugating the consecutive stabilizers as in
Lemma~\ref{chain} reduces completion to multiplication and inversion
on the first subgroup. In particular any two prescribed coset
elements determine the third in its coset, and varying either free
element gives a bijection. The two-error argument of \eqref{cancel}
now gives
\[
 \TV((R_i)_{X_i},U_{C_i})\le(500+800+2\cdot41^2)d^2\le5000d^2.
\]
Pinsker's inequality $\TV(P,R_i)\le\sqrt{\KL(P\mid R_i)/2}=d_i$
finishes the proof.

For sharpness take independent bits of bias $1/2+t$ on $\Z/2\Z$.
Their sum modulo two has bias of magnitude $2^{k-1}|t|^k$ from the
uniform law. For fixed $k$, $\Delta_i=2t^2+O(t^4)$, while the nearest
uniform coset law is at distance $|t|$.
\end{proof}

At $d=0$ the description is exact. The output law can be arbitrary
on $C_1\cdots C_k$. Draw it independently of uniform factors other
than one and complete that factor. Indeed, $P=R_i$ implies this form,
and conversely each product in the chain has $|K_0|^{k-1}$
representations, with any one coordinate uniquely recoverable.
Thus every deletion gives the same law. For $k=2$, taking the same
biased bit twice gives zero defect with a nonuniform marginal.

Independence matters for entropy distance. For example, in
$G=(\Z/2\Z)^N$ draw three independent uniforms with probability
$t$ and otherwise set all three variables to zero. Each marginal
and the sum have the same law $\mu$. Each defect is at most $3b(t)$,
where $b$ is binary entropy, by conditioning on the common switch.
For an independent uniform $U_L$ on any subgroup $L$,
\[
 H(X_1+U_L)-\tfrac12(H(X_1)+\log|L|)
 \ge (1/2-t)\log|L|+(t/2)\log|G|-b(t)/2 .
\]
Indeed condition on the switch for the first entropy and include it
for the upper bound on $H(X_1)$. This diverges uniformly in $L$ if
$t\to0$ and $Nt\to\infty$.

\section{Entropy of independent products}\label{independent}

Entropy versions of sumset estimates go back to Tao \cite{Tao}.
For small entropic doubling, Green, Manners and Tao
\cite[Theorem 1.3]{GMT} give a subgroup approximation in the
discrete abelian setting. We use the matched cosets to derive a
local bound with a binary equality case, keeping track of possible
non-normality. In this section write $\mathsf h(X)$ for differential
entropy relative to Haar measure. For independent $X,Y$ with
densities set $Z=XY$ and
\[
 D=\mathsf h(Z)-\tfrac12(\mathsf h(X)+\mathsf h(Y)),\qquad
 \mathfrak d(S,T)=\mathsf h(ST^{-1})-
                  \tfrac12(\mathsf h(S)+\mathsf h(T)),
\]
using independent copies in $\mathfrak d$. Thus $D=\mathfrak d(X,Y^{-1})$.
Assume the log densities of $X,Y,Z$ are absolutely integrable under
their respective laws. Define, using the branch on $[0,1/2]$ for $b^{-1}$,
\[
 b(t)=-t\log t-(1-t)\log(1-t),\qquad a\star c=a+c-2ac,
\]
\[
 \F(x,y)=b(b^{-1}(x)\star b^{-1}(y)),\qquad
 \LL(x,y)=x+y-\F(x,y)\quad (0\le x,y\le\log2).
\]

\begin{theorem}\label{binary}
There is an absolute $D_0>0$ such that if $D\le D_0$, there is a
compact open $K$ for which
\begin{align}
 m=2\mathfrak d(X,U_K),\qquad n&=2\mathfrak d(Y^{-1},U_K),
 \qquad M=(m+n)/2=O(D),\notag\\
 \F(m,n)-M&\le D\le M.\label{binarybound}
\end{align}
For $mn>0$ lower equality holds precisely when, after left translating
$X$ and right translating $Y$, both are mixtures of $U_K$ and
$U_{rK}$ with second weights $b^{-1}(m),b^{-1}(n)$, respectively,
where $r\in N_G(K)\setminus K$ and $r^2\in K$. When $mn=0$ one law
is uniform on the corresponding coset and the bounds agree.
In particular
\begin{equation}\label{entropysharp}
 D\ge\F(M,M)-M,\qquad
 M\le D\left(1+\frac{2\log2+o(1)}{\log(1/D)}\right)\quad(D\downarrow0).
\end{equation}
The lower curve and the correction coefficient are sharp on the
two-element group.
\end{theorem}

\begin{proof}
\emph{Labels and conditional laws.}
Take $P$ to be the law of $(X,Y,Z^{-1})$ with product $e$ and use
the true marginals for deletion. Then $P=R_3$ and
\[
 \KL(P\mid R_1)=I(Y;Z)=\mathsf h(Z)-\mathsf h(X),\qquad
 \KL(P\mid R_2)=I(X;Z)=\mathsf h(Z)-\mathsf h(Y).
\]
This follows by conditioning and translation invariance.
Thus $D\ge0$, and Lemma~\ref{chain} applies with $d=\sqrt D$ for
small $D$. It gives a common intermediate $K$ and cosets $aK,Kb_0$
for $X,Y$ with tails $O(D)$ and total variation errors $O(\sqrt D)$.
Translate $X$ on the left and $Y$ on the right to make both cosets
$K$. The quantities in the theorem are unchanged.

Write $I=XK$, $J=KY$ for the countable coset labels, and
$E=\one_{\{X\notin K\}}$, $F=\one_{\{Y\notin K\}}$,
$\alpha=\Pr(E=1)$, $\gamma=\Pr(F=1)$. On $F=0$, $I=ZK$. Since
$F$ is independent of $I$, information processing gives
\[
 (1-\gamma)x\le I(I;Z,F)\le2D+b(\gamma),\qquad x=H(I).
\]
One can first apply this to finite coarsenings of $I$ and pass to
the limit. Likewise $(1-\alpha)y\le2D+b(\alpha)$ with $y=H(J)$.
Thus $x+y=o(1)$ uniformly as $D\to0$.

With probabilities $p_i,q_j$ write the conditional laws as $r_i A_i$
and $B_j s_j$ where $A_i,B_j$ are probabilities on $K$. Set
\[
 u=\sum_i p_i\KL(A_i\mid U_K),\quad v=\sum_j q_j\KL(B_j\mid U_K),
 \qquad l=\log|K|.
\]
The entropy assumptions and finite label entropies imply finiteness
of these sums by splitting the densities over cosets. Then
$\mathsf h(X)=l+x-u$, $\mathsf h(Y)=l+y-v$. Convolving with Haar
on the appropriate side removes the internal errors $u,v$, so
$m=x+u$ and $n=y+v$.
Write $w_{ij}=\KL(A_i*B_j\mid U_K)$ and $w=\sum p_iq_jw_{ij}$.
Conditioning gives
\[
 l-w=\mathsf h(Z\mid I,J)\le\mathsf h(Z)\le l+x+y .
\]
In particular $D\le M$ and $M-D=l+x+y-\mathsf h(Z)$.

\emph{Internal convolution.}
A Markov kernel whose rows have total variation diameter $\delta$
contracts relative entropy by a factor at most $\delta$. For
completeness, the smaller mass of the two Jordan parts of $\mu-t\nu$
is $(\mu-t\nu)_+(G)-(1-t)_+$. Match equal masses of the two parts.
After applying the kernel their normalized images are mixtures of
rows, at distance at most $\delta$. Adding back the unmatched mass
of a single sign cannot increase the smaller mass. Integrate this
bound against $dt/t$ and use
\[
 \int_0^\infty\big[(z-t)_+-(1-t)_+-(z-1)\one_{\{t<1\}}\big]\,\frac{dt}{t}
 =z\log z-z+1 \quad(z\ge0).
\]
The integrand is nonnegative. Applying the formula to $z=d\mu/d\nu$
proves the assertion for finite relative entropy.

Convolution on the left by $A_i$ preserves $U_K$ and has diameter
at most $2\TV(A_i,U_K)$. The principal conditional law has variation
error $O(\sqrt D)$ and the other labels have total mass $O(D)$.
Consequently $w\lesssim\sqrt D\,v$. Pinsker and averaging, also with
sides reversed, give
\begin{equation}\label{contract}
 w\le\min(\sqrt{2u}\,v,\sqrt{2v}\,u).
\end{equation}
Since $D\ge(u+v-x-y)/2-w$, this proves $u+v=o(1)$. In particular
all arguments of $\F$ below are in its domain for small enough $D$.

\emph{When both factors leave $K$.}
Put $\xi=x-b(\alpha)$, $\eta=y-b(\gamma)$, the respective conditional
label entropies outside $K$ multiplied by their probabilities.
If exactly one factor leaves $K$, the product recovers its label.
Thus
\[
 \mathsf h(Z\mid E,F)\ge l-w+(1-\gamma)\xi+(1-\alpha)\eta .
\]
Put $d_0=\alpha\star\gamma$, $q=\Pr(Z\notin K\mid E=F=1)$ and
$d_1=d_0+\alpha\gamma q$, with null contributions set to zero.
Data processing through the indicator of $Z\notin K$ gives
$I((E,F);Z)\ge b(d_1)-\alpha\gamma b(q)$.
For exterior label pairs let $q_{ij}=\Pr(Z\notin K\mid I=i,J=j)$.
Including the labels before taking binary entropy yields
\[
 \alpha\gamma b(q)\le\gamma\xi+\alpha\eta+
                  \sum_{i,j\ {\rm exterior}}p_iq_j b(q_{ij}).
\]
If $r_iKs_j=K$ then $q_{ij}=0$. Otherwise the uniform law on
$r_iKs_j$ assigns at least half its mass outside $K$, by equal
volumes and coset separation. If $q_{ij}<1/4$ in this latter case,
Pinsker gives $w_{ij}\ge1/8$. For $q_{ij}\ge1/4$ use
$b(q_{ij})\le4(\log2)q_{ij}$. In all cases
\[
 b(q_{ij})\le4(\log2)q_{ij}+8(\log2)w_{ij}.
\]
Take $D$ small enough that $b'(d_1)>4\log2$ (using a right limit
at zero). Concavity gives $b(d_1)-b(d_0)\ge4(\log2)\alpha\gamma q$,
strict if $\alpha\gamma q>0$. Combining the bounds gives
\begin{equation}\label{loss}
 M-D\le\LL(b(\alpha),b(\gamma))+2\gamma\xi+2\alpha\eta+(1+8\log2)w .
\end{equation}

\emph{Comparison with the binary curve.}
For $a=b^{-1}(s)$ and $c=b^{-1}(t)$ in the interior,
\[
 \partial_s\LL(s,t)=1-(1-2c)\frac{b'(a\star c)}{b'(a)}\ge2c,
\]
with the analogous formula in $t$. Consequently increasing
$(b(\alpha),b(\gamma))$ to $(x,y)$ increases $\LL$ by at least
$2\gamma\xi+2\alpha\eta$, strictly more if
$\alpha\gamma>0$ and $\xi+\eta>0$. On the axes use continuity.

For $0<t\le s$ and small $s$ we also have
\begin{equation}\label{gradient}
 \partial_t\LL(s,t)\ge c_1/\log(1/s)
\end{equation}
for an absolute $c_1>0$. Indeed, if $c\le a/2$ then
$b'(c)\ge b'(a)+\log2$ and $b'(a\star c)\le b'(a)$.
If $a/2\le c\le a$ then $a\star c\ge5a/4$ for small $a$ and
$b'(a\star c)\le b'(a)-\log(5/4)$, while $b'(c)\ge b'(a)$.
Substitute these estimates and $b'(a)\le2\log(1/s)$ for small
$s=b(a)$, the latter following from $b(a)\sim a\log(1/a)$.

When $u,v>0$ integrate \eqref{gradient} for the smaller coordinate
on the second half of $(x,y)+\lambda(u,v)$, $0\le\lambda\le1$.
The larger coordinate there is at least $\max(u,v)/2$. Hence
\[
 \LL(m,n)-\LL(x,y)\ge
 \frac{c_2\min(u,v)}{\log(2/\max(u,v))}>(1+8\log2)w
\]
for small $D$, by \eqref{contract} and
$\sqrt z\log(2/z)\to0$. If either error vanishes then $w=0$ and
monotonicity suffices, with strict increase if $mn>0$ and exactly
one error is positive. This proves $M-D\le\LL(m,n)$, equivalent
to the lower bound in \eqref{binarybound}.

\emph{Equality and asymptotics.}
For $mn>0$, equality forces $u=v=0$, hence $\alpha\gamma>0$,
and then $\xi=\eta=q=0$. There is just one exterior coset on each
side, say $rK,Ks$. The uniform product of these cosets must lie
in $K$, so $rKs=K$ by equality of volumes and openness. Thus $r$
normalizes $K$ and $s\in Kr^{-1}$. If $rK\ne Ks$, the two possible
single departures give disjoint output cosets. Observing $Z$ would
then convey strictly more information about $(E,F)$ than observing
$\one_{\{Z\notin K\}}$. Equality requires $rK=Ks$, equivalently
$r^2\in K$. Conversely in this case the output label is the binary
sum of two independent bits and the conditional laws are uniform.
When $mn=0$ the assertion follows from $m=x+u$, $n=y+v$.

At fixed sum, $\F(m,n)$ is minimized at $m=n$. Indeed for $a\ge c$
the difference of its first and second partial derivatives is
nonnegative since $(1-2a)b'(a)$ is decreasing. With $M=b(t)$,
\[
 2M-b(2t(1-t))=2t\log2+O(t^2\log(1/t)),\qquad
 t\sim M/\log(1/M).
\]
As $M=o(1)$, the bounds imply $M\sim D$ for positive $D\to0$ and
then \eqref{entropysharp}. Independent bits with equal small parameters
attain the correction. The other subgroup on the two-element group
would give $M=\log2-b(t)$ and cannot realize $M=o(1)$.
\end{proof}

In particular $\alpha,\gamma=O(D/\log(1/D))$ for small positive $D$
by $b(\alpha)\le m$, $b(\gamma)\le n$. If $G$ is compact connected
then $K=G$ and \eqref{contract} gives $u+v=2D+O(D^{3/2})$.

\begin{corollary}[One bit]\label{bit}
For independent discrete variables on any group, if
$H(X),H(Y)\le\log2$, then $H(XY)\ge\F(H(X),H(Y))$.
Equality is attainable for every such pair of entropies on any group
containing an involution.
\end{corollary}
\begin{proof}
Restrict to the countable subgroup generated by the supports.
Use $K=\{e\}$ and translate largest atoms to $e$. The bound on
entropy implies $\alpha,\gamma\le1/2$ by the negative logarithm of
the largest mass. If the largest output mass is at most $1/2$ we
are done. Otherwise that atom is $e$. Indeed for $z\ne e$ and
$p=\Pr(X=z)$,
\[
 \Pr(XY=z)\le(1-\alpha)\gamma+p(1-\gamma)+(\alpha-p)\gamma
            \le\alpha\star\gamma\le1/2 .
\]
Thus $d_0\le d_1<1/2$. Now $u=v=w=0$ and all $q_{ij}$ are zero or
one. In deriving \eqref{loss} it suffices to use $b(d_1)\ge b(d_0)$.
The first partial derivative bound for $\LL$ holds throughout the
square by continuity of the integrated inequality, proving the claim.
Two independent variables on a subgroup of order two give equality.
\end{proof}

Jog and Anantharam \cite{JA} obtained the binary curve in their
entropy power theorem for abelian groups of order a power of two.
Corollary~\ref{bit} concerns a lower bound on a restricted entropy
range. It does not assert convexity of the optimal entropy function
of each group, a conjecture disproved in \cite{RR}.

\subsection{Product sets}
Here is a set version of the two-sided estimate for Young.

\begin{corollary}\label{energy}
For sets of positive finite Haar measure let
$\mathcal E=\|\one_A*\one_B\|_2^2/(|A||B|)^{3/2}$. Then
\[
 1-\mathcal E\asymp
 \min\left\{1,\inf_{a,K,b}
 \left(\frac{|A\triangle aK|}{|A|}+\frac{|B\triangle Kb|}{|B|}\right)\right\},
\]
where $K$ ranges over compact open subgroups. If the actual product
$AB$ is measurable and $|AB|\le(1+\eps)\sqrt{|A||B|}$ for sufficiently
small $\eps$, then $A\subset aK$, $B\subset Kb$, $AB=aKb$ for such
a triple.
\end{corollary}
\begin{proof}
Use \eqref{square} at $(4/3,4/3,2)$ for normalized indicators and
the reflected norming functional. The deficit is $1-\sqrt{\mathcal E}$.
The square of the modulus distance in the $M_p$ coordinates is
$2-2|A\cap C|/\sqrt{|A||C|}$. When small this is comparable to
$|A\triangle C|/|A|$, by separating the ratio of the smaller volume
to the larger and the fraction missing from the smaller set.
Conversely take the corresponding third model with trivial phase and
apply \eqref{converse} and duality. Outside the small-error ranges
the truncation by one gives the stated comparison.

Cauchy--Schwarz on $AB$ gives $\mathcal E\ge(1+\eps)^{-1}$.
The two interior parts therefore each occupy $1-O(\eps)$ of the
respective coset. Two subsets of $K$ of density exceeding half
multiply to $K$ by intersection, so $aKb\subset AB$. A single point
in $A\setminus aK$ would multiply the interior part of $B$ into a
disjoint coset of measure $|K|$, adding $(1-O(\eps))|K|$ to the
product measure. This contradicts the hypothesis since both input
measures are $(1+O(\eps))|K|$. The other side is identical.
\end{proof}

\section{Exact finite checks}\label{checks}

The accompanying \texttt{verify\_certificates.py} tests the algebraic
identities and selected examples. It uses integers, rational numbers,
formal linear combinations of logarithms of primes and the ring
$\Z[\omega,i]$ with $\omega^2+\omega+1=0$, $i^2=-1$.
All analytic estimates, equality characterizations and optimal asymptotic
powers are proved above; these finite-group calculations serve as
independent exact checks of the underlying algebraic identities.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Group & $ABC=w$ & Cosets & Fourier models & Flows & Reverse & Vectors\\
\midrule
$S_3$ &216&18&32&27&36&364\\
$A_4$ &1728&50&111&27&120&1040\\
$D_4$ &512&35&76&8&80&3280\\
$Q_8$ &512&19&44&64&48&3280\\
\bottomrule
\end{tabular}
\end{center}
Here $D_4$ has order eight. The second column counts all triples
$(A,B,w)$ used to test the three completions. On $S_3$ the script
also tests all $15\,183$ ordered triples of equally large nonempty
supports. Exactly $68$ allow every pair to complete to product $e$,
including $18$ with unequal left and right stabilizers for the first
support. Of $4096$ pairs of signs on $S_3$, exactly eight can be
completed to equality on the whole group. The script separately
checks the common-support construction of Theorem~\ref{coupled}
on all $63$ nonempty subsets.

For every subgroup and right coset we test all linear characters,
using the regular representation Gram matrix, convolution and
irreducible character traces independently in \eqref{fourth}.
Nonconstant moduli, non-character phases and exterior mass supply
strict examples. A perturbed four-factor family in each group tests
the Hellinger comparisons and the quadratic cancellation.
The graph column counts conserved assignments on the complete graph
on four vertices, for cyclic subgroups of orders $3,3,2,4$, respectively.
All sixteen tree coordinate systems are checked in each case. The
reverse column counts coset chains tested at $p_1=p_2=1/2$, $r=1/3$.

For the last column we compute the rank of the translate matrix
by integer row reduction. We take all nonzero $\{0,1,-1\}$ vectors
up to sign in the three smaller groups, and support size at most
three together with the generated real models in $A_4$.
Of $7964$ vectors, $209$ have product one, $75$ have product $4/3$,
and $128$ have product $3/2$. An index-three non-normal example
in $S_3$ tests the determinant probabilities. For entropy we compare
$432$ pairs of two-coset mixtures with exterior weights $1/7,1/8$
by integer products at a common denominator. These examples test
the equality criterion without assuming they fall under the
small-deficit threshold.

Finally use $G=\mathbb Q_2\rtimes\Z$ with multiplication
$(x,l)(y,m)=(x+2^l y,l+m)$. In layer $l$ the left Haar density
relative to additive Haar measure is $2^l$ and $\Delta(x,l)=2^l$.
Take $K=\mathbb Z_2\times\{0\}$ with mass one and chain representatives
$(0,l),(0,m)$ between identity endpoints. The additive coordinates
in the three cosets are $i,2^{-l}j,2^{-m}k$ for $i,j,k\in\mathbb Z_2$.
The product constraint is $i+j+k=0$. For $-2\le l,m\le2$ the script
checks the deletion charts modulo eight, the forward and reverse
weights, and a nonconstant reverse input. Since every finite group is unimodular, this discrete $2$-adic model
supplies an explicit non-unimodular test case.

\end{document}